\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{xcolor,tikz,listings}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{xurl}
\definecolor{ink}{HTML}{16394C}
\definecolor{ocean}{HTML}{036B76}
\definecolor{rust}{HTML}{983E1E}
\definecolor{slate}{HTML}{495766}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ocean]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Ce Shen},pdftitle={Optimal Repairs for Saturating Byte Dot Products with lean-quantization and lean-quant-audit},
  pdfkeywords={quantized matrix multiplication, saturating arithmetic, perfect matching, Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\githome}{https://github.com/shencebebetterme}
\tikzset{box/.style={draw=ink,rounded corners=1pt,fill=ink!3,align=center,
  inner sep=5pt,font=\small},arr/.style={-{Stealth[length=4.4pt]},semithick,ink}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalfont
  \vskip 1em
  {\small\scshape\authors\par}\vskip .35em
  \footnotesize
  \def\address##1##2{##2\par}%
  \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}%
  \addresses
  \endgroup
  \global\let\addresses\@empty}
\makeatother
\title[Repairs with lean-quantization and lean-quant-audit]{Optimal Repairs for Saturating Byte Dot Products\\with \texttt{lean-quantization} and \texttt{lean-quant-audit}}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 30, 2026}
\keywords{quantized matrix multiplication, saturating arithmetic, perfect matching, Lean 4}
\newcommand{\qsrc}[2]{\href{\githome/lean-quantization/blob/a879c06724a2625516683b784b7ccac313d7aac3/Quantization/#1.lean}{\code{#2}}}
\newcommand{\asrc}[2]{\href{\githome/lean-quant-audit/blob/f0189bc9d044d8d8f13e84469170fe7aa7c205be/DeploymentAudit/#1.lean}{\code{#2}}}
\newcommand{\sat}{\operatorname{sat}}
\newcommand{\clip}{\operatorname{clip}}

\newcommand{\room}{\rho}

\newcommand{\one}[1]{\mathbf 1_{\{#1\}}}
\subjclass[2020]{Primary 90C27. Secondary 05C70, 65Y04, 68V20}
\begin{document}
\begin{abstract}
An integer dot product can saturate on pairs of products long before its
accumulator overflows. Two Lean~4 libraries offer different remedies.
\texttt{lean-quantization} certifies a pairing of rows, while
\texttt{lean-quant-audit} constructs a repair valid under every pairing.
We relate the checkers on the same input bytes and study the smallest
sparse correction for three guarantees on row order. With a common order in both
passes, minimum support reduces to minimum-cost perfect matching, with
odd-cut certificates checked in Lean. For a fixed primary order and an
independently repacked correction, we give an exact support formula based
on the excesses of the primary pairs. Choosing the primary pairing remains a matching
problem through magnitude 96 and becomes NP-complete in decision form
for weights zero and 97. When both passes admit arbitrary
orders, we characterize how much additional correction mass is required to
minimize support. Sorting the resulting prices gives the minimum mass
for every intermediate support budget. Minimizing the number of
gathered rows across columns instead gives a vertex cover problem
after removing rows forced by a three-entry inequality. We formalize
the support bounds, price formula and gather criterion in Lean 4.
Across 36 projections of a quantized encoder, sharing one order among the
query, key and value matrices costs 7,519 correction entries. Requiring
the correction to tolerate arbitrary repacking costs another 135 entries
for those primary orders. With both passes freely repacked, the minimum
gather uses 15,697 of 16,128 rows across 24 groups.
\end{abstract}
\maketitle

\section{Which order is guaranteed?}
The instruction \texttt{PMADDUBSW} multiplies unsigned bytes by signed
bytes, adds adjacent products in pairs, and saturates each pair to a signed
word~\cite{intel}. Widening a saturated result loses information. Consider
\[
  w=(127,1,127,1),\qquad x=(255,0,255,0),\qquad z=7.
\]
The centered dot product is $62\,978$. Adjacent pairs give this answer.
Permute \emph{both} operands to order $(0,2,1,3)$. Now the first pair
contributes $32\,767$ in place of $64\,770$. Subtracting the same
zero-point compensation gives $30\,975$. The error is entirely due to
which two lanes meet first.

The effect is documented in inference runtimes~\cite{ort,dnn}. A library
author faced with a fixed quantized checkpoint may have considerable control
over packing in one kernel and very little in another. Can the checkpoint's
integer linear map be preserved for \emph{all} byte inputs, using only the
same narrow arithmetic? We write the original matrix as $W=P+R$ and ask
how few entries of the correction $R$ need to be nonzero. Both $P$ and $R$
must individually avoid saturation for every permitted order. That last
condition rules out relying on cancellation between saturations in two
passes.

We distinguish three contracts (Table~\ref{tab:regimes}). In the first,
a compiler can prescribe every pair. In the second, the original pairing
is retained in the main kernel, but a sparse correction may be gathered
and repacked. In the third, each pass must tolerate any packing. There is
a second choice even in this last case. One can minimize the sum of absolute
corrections, their number, or the number of rows gathered across columns.
These objectives describe different costs.

\begin{table}[tb]
\caption{Order contracts. A pairing denotes a partition of the reduction
indices into pairs. The cost is counted before applying a batch.}
\label{tab:regimes}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
& Primary & Correction & Optimization method\\
\midrule
I   & chosen & same pairs & matching dual, \S\ref{sec:match}\\
II  & fixed & arbitrary & excess allocation, \S\ref{sec:hybrid}\\
III & arbitrary & arbitrary & magnitude thresholds, \S\ref{sec:free}\\
\bottomrule
\end{tabular}
\end{table}

We develop the comparison in Lean~4~\cite{lean}, using two public
libraries. \href{\githome/lean-quantization/tree/a879c06724a2625516683b784b7ccac313d7aac3}{\texttt{lean-quantization}}
connects matching certificates to actual signed-byte costs.
\href{\githome/lean-quant-audit/tree/f0189bc9d044d8d8f13e84469170fe7aa7c205be}{\texttt{lean-quant-audit}}
supplies a permutation-invariant, minimum-mass repair.
Section~\ref{sec:client} runs both on a single byte array. The proof
that relates their tests explains why the same arithmetic condition
gives rise to different optimization problems. We extend the analysis with
two support theorems for contracts II and III and a formula for the
additional mass needed to meet a given support budget. We also
characterize the feasible gather masks under III and certify a minimum
one. For contract II we prove a sharp complexity threshold for choosing
the primary pairing. A model experiment measures each change of contract
on the same weights.

\section{The arithmetic contract}
For a single column of $K$ signed bytes $w_i\in[-128,127]\cap\Z$, an
activation vector $x$ of unsigned bytes and an unsigned byte $z$, the
reference value is
\begin{equation}\label{eq:dot}
  T_w(x,z)=\sum_i(x_i-z)w_i .
\end{equation}
The weight zero point is zero. For a matching $M$, the modeled result is
\[
  \sum_{\{i,j\}\in M}\sat(x_iw_i+x_jw_j)-z\sum_iw_i,\qquad
  \sat(u)=\max(-32768,\min(32767,u)).
\]
An odd last lane, when allowed, contributes its ordinary product. In
Sections~\ref{sec:match} and~\ref{sec:hybrid} we use even $K$. An order
permutes complete activation--weight lanes. Reordering a single operand
would change~\eqref{eq:dot} even in exact arithmetic.

\begin{lemma}[Pair test]\label{lem:test}
Two signed bytes $b,c$ are exact for all unsigned-byte inputs if and only if
$\abs{b+c}\le128$. A scheduled column is exact on all inputs if and only if
each of its pairs passes this test. A column is exact under every permutation
if and only if every two distinct positions pass.
\end{lemma}
\begin{proof}
For opposite signs the two products can only cancel or lie between the
extremal single products, of magnitude at most $255\cdot128=32640$.
For equal signs the largest magnitude is $255\abs{b+c}$. The next
integer step gives $255\cdot129=32895$, outside either limit. On a
violating pair set both inputs to $255$ and the rest to zero. The
compensation is identical on both sides, so the resulting defect remains
visible in the final answer. Any two positions can be made adjacent as
the first pair.
\end{proof}

See \qsrc{Pair/Scalar}{all_activations_iff} and
\asrc{Kernel}{clean_iff}. We call a column passing the all-permutations
test \emph{clean}. All its sublists are clean. Equivalently, for each
sign separately the two largest magnitudes sum to at most $128$, with
zeros supplied for missing entries. Multiplicities count.

\subsection{Where the word size enters}
A narrow sum and a widened reduction require separate arguments. Under
$K\le16384$, even the coarse bound $32768K+255\cdot128K$ fits a signed
32-bit accumulator. The first summand covers any prefix of any permutation
of the narrow terms. The second covers the full compensation.
\asrc{Word}{partial_fits} and \asrc{Word}{run32_exact} connect this
bound to \code{BitVec 32}. For at most 8192 primary pairs,
\qsrc{Pair/Repair}{execute_exact} also allows the two legal narrow
pieces of each repaired pair to be widened and reduced in arbitrary order
with compensation computed from the original weights. With independently
scheduled passes we can instead accumulate each centered result separately.
Their exact sum is $T_w$ by linearity, and $\abs{T_w}\le255\cdot128K$.
These sufficient extent bounds do not characterize the largest safe $K$.

\subsection{One matrix, two Lean interfaces}\label{sec:client}
The first operational choice is what to give the checker.
Suppose the packer can commit to an order. The \code{Quantization}
namespace separates the scalar instruction in
\qsrc{Pair/Scalar}{Pair.Scalar} from row-major byte indexing in
\qsrc{Assignment}{Assignment}. The module
\qsrc{AssignmentMatching}{AssignmentMatching} consumes a proposed
perfect matching together with a lower bound on its cost. The
producer can be changed without changing the proof of the bound.
When order is under the control of a later pass, the input to
\code{DeploymentAudit} is instead a column of signed integers.
\asrc{Optimal}{Optimal} finds a cap for each sign,
\asrc{Split}{Split} turns these caps into two columns, and
\asrc{Kernel}{Kernel} interprets the safety tests as statements about
scheduled dot products. The \asrc{Mask}{Mask} and \asrc{Plan}{Plan}
modules lift a chosen split to a common gather across output columns.

Listing~\ref{lst:pair} uses only the two public libraries.
Rows are numbered from zero. There is one output column. The second
call reads this column from exactly the bytes used by the first.
\begin{lstlisting}[float=htbp,caption={Two pairings of the same four rows (\texttt{PairClient.lean})},label={lst:pair}]
import Quantization.AssignmentMatching
import DeploymentAudit.Split
open Quantization.Assignment.Matching
open Quantization.Assignment (weight pairCost)

def raw : ByteArray := $\langle$#[127, 1, 127, 1]$\rangle$
def cert : Certificate :=
  $\langle$[(0,1), (2,3)], 1, #[0,0,0,0], []$\rangle$

theorem paired : Optimal 4 (pairCost raw 1) cert.pairs $\land$
    total (pairCost raw 1) cert.pairs = 0 :=
  $\langle$accept_optimal (by decide +kernel), by decide +kernel$\rangle$

def col := (List.range 4).map fun i => weight raw 1 i 0
theorem capped :
    DeploymentAudit.correction col = [63,0,63,0] :=
  by decide +kernel
\end{lstlisting}
The certificate pairs the two adjacent lanes twice, with denominator
one, four zero vertex prices and no cut prices. The first proof uses
kernel reduction on the input and the library theorem for the
universal conclusion. The second result is different. An arbitrary
permutation could put the two occurrences of $127$ together. The cap
for this column is $64$, so the repair sends $63$ units from
\emph{each} occurrence into the second pass. Both answers are optimal
for the objectives stated in Sections~\ref{sec:match} and~\ref{sec:free}.

\subsection{Using a row oracle to check a column contract}
A caller may already have a fast routine for evaluating one edge.
Can that routine also discharge the all-orders condition?
\code{pairEdge} scans a pair of rows and counts offending columns.
Listing~\ref{lst:edge} gives the exact connection. It
uses the library equality \qsrc{Assignment}{pairEdge_eq} between the
executable scan and its counting specification.
\begin{lstlisting}[float=htbp,caption={From pair costs to safety under every order (\texttt{EdgeClient.lean})},label={lst:edge}]
import Quantization.AssignmentMatching
import DeploymentAudit.Split
open Quantization.Assignment DeploymentAudit

theorem freeEdge (w : ByteArray) (n i j : Nat) :
    pairEdge w n i j = 0 $\leftrightarrow$
    $\forall$ t < n, Bound (weight w n i t) (weight w n j t) := by
  rw [pairEdge_eq]
  simp only [pairCost, List.countP_eq_zero, List.mem_range,
    decide_eq_true_eq, Bound]
  exact forall_congr' fun t => forall_congr' fun _ => by omega

theorem freeRows (w : ByteArray) (n : Nat) (rs : List Nat) :
    rs.Pairwise (fun i j => pairEdge w n i j = 0) $\leftrightarrow$
    $\forall$ t < n, Clean (rs.map fun i => weight w n i t) := by
  induction rs with
  | nil => simp [Clean]
  | cons i is ih =>
    rw [List.pairwise_cons, ih]
    simp only [List.pairwise_cons, freeEdge, List.map_cons,
      Clean, List.forall_mem_map]
    exact $\langle$fun h t ht => $\langle$fun j hj => h.1 j hj t ht, h.2 t ht$\rangle$,
      fun h => $\langle$fun j hj t ht => (h t ht).1 j hj,
                fun t ht => (h t ht).2$\rangle$$\rangle$
\end{lstlisting}
In \code{freeEdge}, a zero count means that no column violates the
signed bound. The induction in \code{freeRows} interchanges the
quantifiers over a column and a later occurrence in the row list.
Consequently a client with a complete table of edge costs can test
every column without first materializing a transposed matrix. Checking
just the edges in one matching would lose this implication, as the
first example demonstrates.

The statement uses the total library accessor \code{weight}. For a
physical $K$-by-$N$ matrix the caller must supply $KN$ bytes and use
row indices below $K$. The matching checker verifies the shape and
the row permutation. The lemma alone also applies to repeated row
indices, treating them as repeated occurrences. It authenticates
neither the file layout nor the row list chosen by the caller.

\section{A common pairing for both passes}\label{sec:match}
Fix a primary pair $(b,c)$ and define its signed excess
\[
  t=b+c-\clip_{[-128,128]}(b+c).
\]
Use the split $(b,c)=(b,c-t)+(0,t)$. If $t\ne0$, the two operands
have the sign of $t$ and $\abs{t}\le\min(\abs b,\abs c)$. Thus all
pieces are signed bytes, including the extreme $t=-128$. Their sums
pass Lemma~\ref{lem:test}. Any repair with a safe primary must move the
pair sum by at least $\abs t$, so the triangle inequality gives the
same lower bound for the sum of absolute corrections. It must also change
at least one entry when $t\ne0$. The displayed split attains both bounds
(\qsrc{Pair/Scalar}{repair_range}, \qsrc{Pair/Scalar}{repair_minimum}).

\subsection{From coefficients to a perfect matching}
A matrix $W$ has $K$ rows and $N$ columns. A common activation permutation
forces the same row pairing across columns. Give edge $\{i,j\}$ the cost
\begin{equation}\label{eq:edge}
 C_{ij}=\sum_{c=1}^N \one{\abs{W_{ic}+W_{jc}}>128}.
\end{equation}
For a perfect matching $M$, the minimum support is exactly
$\sum_{ij\in M} C_{ij}$. This follows by summing the pairwise lower
bounds over disjoint positions and using the split above at each position.
The value is still a lower bound for competitors allowed to change
\emph{both} coefficients of any pair. If several matrices must share
the same activation permutation, concatenate their columns. The cost of
each edge is then the sum of the original costs. The join hypotheses in
\qsrc{AssignmentMatching}{accept_qkv_minimum} express this requirement
for three byte arrays.

\begin{proposition}[Checkable matching bound]\label{prop:dual}
Let $D$ be a positive integer, $y_i$ integer vertex prices and $q_S$
nonnegative integer prices on odd-cardinality vertex sets. Write
$\delta(S)$ for the edges meeting $S$ once. If
\begin{equation}\label{eq:dual}
 y_i+y_j+\sum_{S\colon ij\in\delta(S)} q_S \ \le\ D C_{ij}
 \qquad (i<j),
\end{equation}
then every feasible repair under contract I has support at least
$(\sum_i y_i+\sum_S q_S)/D$. A perfect matching attaining equality
with the sparse split is optimal.
\end{proposition}
\begin{proof}
Sum~\eqref{eq:dual} on the competitor's matching. Each vertex is used once.
Counting incidences in $S$ gives $\abs S=2e_S+\abs{M\cap\delta(S)}$,
where $e_S$ counts internal matching edges. Every priced cut is crossed
at least once. Nonnegativity of the cut prices gives the stated bound.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,vertex/.style={circle,draw=ink,fill=white,
 minimum size=6.4mm,inner sep=0pt,font=\small},font=\small]
\draw[densely dashed,rust,thick,rounded corners=8pt,fill=rust!3]
  (-.64,-1.38) rectangle (3.12,1.38);
\node at (1.22,1.7) {$S=\{0,1,2\}$};
\node at (6.8,1.7) {$S^{\mathrm c}=\{3,4,5\}$};
\foreach \i/\a/\b in {0/0/.84,1/0/-.84,2/2.45/0,3/5.55/0,4/8/.84,5/8/-.84}
  \node[vertex] (v\i) at (\a,\b) {\i};
\draw[slate] (v0)--(v2)--(v1) (v4)--(v3)--(v5);
\draw[ocean,line width=1.8pt] (v0)--(v1) (v4)--(v5);
\draw[rust,line width=1.8pt] (v2)--(v3) node[midway,above=2pt] {$1$};
\node[right] at (v0 |- v2) {$0$};
\node[left] at (v5 |- v3) {$0$};
\node at (4,-1.79) {Dual prices $q_S=1,\ y_i=0$ for every $i$, and scale $D=1$};
\end{tikzpicture}
\caption{A certificate that needs an odd cut. Every edge within a triangle
costs zero. All nine edges between triangles cost one, with only the
chosen one drawn. Thick edges form a minimum perfect matching.}
\label{fig:cut}
\end{figure}

This is weak duality for Edmonds' matching polytope~\cite{edmonds}.
It can be checked with integer arithmetic even when the producer works
with half-integral vertex prices. To see why vertex prices alone can fail,
use six rows in two triples. Give each of the nine cross edges its own
column, with value $100$ at its endpoints and zero elsewhere.
Figure~\ref{fig:cut} gives the costs. Summing the six within-triple
inequalities with no cut prices gives $2\sum y_i\le0$. Yet every
perfect matching pays at least one. The file
\href{\githome/lean-quantization/blob/a879c06724a2625516683b784b7ccac313d7aac3/examples/assignment/OddCut.lean}{\code{OddCut.lean}}
checks the witness by kernel reduction and proves the gap for all
vertex prices.

The production checker tests the dimensions, vertex cover by disjoint
pairs, scale, odd masks, edge inequalities and equality of the primal and
dual values. It can discharge a nonpositive left side without inspecting
any more columns. The theorems
\qsrc{AssignmentMatching}{accept_optimal} and
\qsrc{AssignmentMatching}{accept_sparse_minimum} separate the graph
result from its interpretation as a repair. The optional producer starts
with a fixed-point-free assignment. It combines the two directed prices
at each vertex and searches tight edges for a perfect matching, pricing
odd components to add further tight edges. This heuristic can fail to
find a certificate. Soundness is independent of its success rate.

\section{Repacking the correction independently}\label{sec:hybrid}
A correction row may contain just one nonzero coefficient. Compacting
the rows can make two formerly distant corrections adjacent. The cost of
preventing this collision depends on the other pairs in the column.

Fix the primary matching. For each column, group its nonzero excesses by
sign. Inside one group let $d_1,\ldots,d_n$ be their magnitudes, so
$1\le d_i\le128$. A split of demand $d_i$ supplies magnitudes $a_i,b_i$
on that pair. Define
\[
 B=n+\#\{i:d_i>64\},\qquad
 \room(d)=
 \begin{cases}
 d&d\le64,\\
 \lceil d/2\rceil&d>64.
 \end{cases}
\]
The value $\room(d)$ is the smallest possible maximum piece if we spend
one entry for a small demand and two for a large demand.

\begin{theorem}[Free correction]\label{thm:hybrid}
Under contract II the minimum support, summed over columns and signs, is
the sum of
\begin{equation}\label{eq:save}
 B-\one{\exists i\colon d_i>64,\ d_i+\room(d_j)\le128\ \text{for all }j\ne i}.
\end{equation}
An optimum also attains the minimum mass $\sum_i d_i$ in each group.
\end{theorem}
\begin{proof}
Orient each offending pair by its excess sign. A competing residual,
possibly of mixed signs, must supply an oriented sum of at least $d_i$
for its primary to be safe. Keep only the positive parts in this
orientation. Then $a_i+b_i\ge d_i$ and
\begin{equation}\label{eq:fits}
 a_i+b_i\le128,\qquad
 \max(a_i,b_i)+\max(a_j,b_j)\le128\quad(i\ne j).
\end{equation}
Indeed, two retained positive values were an allowed residual pair, and
a single retained magnitude is at most $128$. The reduction ignores
corrections on safe primary pairs and can only decrease support and mass.
The groups charge disjoint positions.

Spend $B$ entries by leaving each small demand on one lane and dividing
each large demand as evenly as possible. All pieces are at most $64$.
If the indicator in~\eqref{eq:save} is one, replace the distinguished
split by $(0,d_i)$. The test is exactly what is needed for that lane to
coexist with all the others. Restore signs and subtract the pieces from
the corresponding primary bytes. Since each $d_i$ is at most either
original magnitude in that pair, this never reverses a sign and realizes
the clipped sum. Opposite signs cannot cause a conflict in the residual.
The constructed mass is the sum of the demands.

Conversely, a solution costing less than $B$ must supply some large demand
with a single entry at least $d_i>64$. There is room for only one such
entry. Every other large demand therefore needs two entries and every
small demand at least one. To improve on $B$ there can be no extra entry
on a small demand. Hence every other pair has maximum at least
$\room(d_j)$. Equation~\eqref{eq:fits} gives the indicator condition and
bounds the saving by one.
\end{proof}

The predicate in~\eqref{eq:save} can be tested in linear time. Choose a
smallest large demand $u$. If a larger pivot $v$ succeeds then the only
new comparison is with $v$ itself. It follows from
$u+\lceil v/2\rceil\le v+\lceil u/2\rceil$. Ties refer to distinct
occurrences. Store the largest small demand and the largest other large
demand. For example $(80,70,48)$ permits $(40,40),(0,70),(0,48)$.
Changing $48$ to $60$ forces five entries. Splitting the $60$ would
remove the conflict with $70$ at the cost of the very entry being saved.

\subsection{The loss from choosing the order first}
Consider the four-row matrix
\[
 W=\begin{pmatrix}0&70&70\\0&120&120\\20&127&127\\110&127&127\end{pmatrix}.
\]
Using one-based indices, $(12)(34)$ costs five entries under I and seven
under II. In each of the repeated columns its demands are $62$ and $126$.
Each other matching costs four under I and eight under II, with demands
$69$ and $119$ in each repeated column. Thus \emph{every} minimizer for I
can be strictly suboptimal for II,
so committing to a pairing before choosing the order contract can
be costly. There is also a change in complexity when the primary
order becomes a decision variable.

\subsection{A sharp threshold for choosing the primary pairs}

\begin{theorem}\label{thm:joint}
Allow the primary matching in contract II to be chosen, with one
matching shared by all columns. If all weights have magnitude at most
96, the minimum support equals the minimum in contract I. For weights
in $\{0,97\}$, deciding whether the support can be at most a given
budget is NP-complete, even with at most four nonzeros per column.
Here the dimensions are unbounded and the widened arithmetic is exact.
\end{theorem}

\begin{proof}
When the magnitudes are at most 96, each excess has magnitude at most
$2\cdot96-128=64$. The one-entry split of Section~\ref{sec:match}
then gives a clean residual, for \emph{every} primary matching.
Minimum-cost perfect matching solves the problem.

At 97 a new interaction appears. Two 97s paired together create
demand 66. A column with one such demand costs one entry. Two such
demands in the same column cost three entries. Indeed $66+66>128$
excludes two singletons, and splitting just one into $33+33$ works.
We exploit the additional unit of cost to count edges whose endpoints
receive the same label.

Reduce from simple Max-Cut~\cite{simplecut}. Given an undirected graph
$G$ with $m$ edges, introduce four rows $L_0,L_1,R_0,R_1$ at each
vertex. A legal pair joins a left row to a right row at the same vertex.
A matching using only legal pairs has two choices at each vertex $v$.
Its bit $b_v$ records which $R$ is paired with $L_0$
(Figure~\ref{fig:bits}). For every ordered pair of distinct rows that is
illegal, include $3m+1$ copies of a column supported on those two rows.
Every nonzero throughout the construction equals 97. An illegal
matching therefore costs more than $3m$, while a legal matching pays
nothing on these columns.

For each graph edge $uv$ include two more columns, one for each
$t\in\{0,1\}$. Column $t$ is supported on $L_0,R_t$ at $u$ and
$L_0,R_t$ at $v$. For a legal matching its demands are precisely the
occurrences of $b_u=t$ and $b_v=t$. If the bits differ, each column
costs one. Otherwise one costs three and the other zero. Thus the best
support for the matching is
\[
                 3m-\#\{uv\in E(G): b_u\ne b_v\}.
\]
All bit assignments are realizable. A cut of size at least $q$ exists
if and only if support at most $3m-q$ is possible, for $0\le q\le m$.
The construction is polynomial. A matching and two byte matrices are
a polynomial witness, checked by the pair test.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  dot/.style={circle,draw=ink,fill=white,inner sep=1.8pt}]
\foreach \shift/\bit/\a/\b in {0/0/0/1,3.9/1/1/0}{
  \begin{scope}[xshift=\shift cm]
    \node at (.8,.59) {$b_v=\bit$};
    \draw[ocean,very thick] (0,0)--(1.6,-\a);
    \draw[slate,thick,densely dashed] (0,-1)--(1.6,-\b);
    \foreach \i in {0,1}{
       \node[dot,label=left:$L_{\i}$] at (0,-\i) {};
       \node[dot,label=right:$R_{\i}$] at (1.6,-\i) {};
    }
  \end{scope}
}
\node[anchor=west,inner sep=0pt] at (7,-.27)
  {\begin{tabular}{@{}crrc@{}}
    \toprule
    $(b_u,b_v)$ & $t=0$ & $t=1$ & Sum\\
    \midrule
    $(0,0)$ & 3&0&3\\
    $(0,1),(1,0)$ &1&1&2\\
    $(1,1)$ &0&3&3\\
    \bottomrule
  \end{tabular}};
\end{tikzpicture}
\caption{The two legal matchings at one vertex. The solid edge
determines its bit. The table gives the minimum correction support
for the two test columns of one graph edge.}\label{fig:bits}
\end{figure}

The file \code{anc/Joint.lean} proves the small-demand bound and the
reduction on columns represented by the rows containing 97.
\code{Joint.sparse} checks distinctness and the four-row bound.
\code{Joint.charge_exact} derives the cost from \code{Residual.optimum}.
The equivalence \code{Joint.matrix_iff} quantifies over all primary
matchings, represented by fixed-point-free involutions, and feasible
residuals for each constructed column. The polynomial size argument
and invocation of the known complexity of Max-Cut are external.

As a check of the constants, \code{anc/cycles.py} enumerates the
11 labelled simple graphs on one through three vertices. It tries every
perfect matching of the rows, including illegal ones, at both weights.
All 166,746 graph, matching and weight combinations enter the calculation.
The optimum on the triangle is six at 96 and seven at 97. The script
enumerates splits directly for each possible number of offending pairs.

\section{Free packing in both passes}\label{sec:free}
Under contract III there is no preferred pairing. Both columns must be
clean. For support and mass we may restrict the primary coefficient $p_i$
to the interval joining zero to $w_i$. Projecting it onto that interval
moves each of $p_i$ and $w_i-p_i$ towards zero without crossing zero,
and therefore preserves cleanliness and never increases either cost.
In particular we may solve separate problems on the two lists of
magnitudes, one for each sign.

Write $v_i\in[0,128]\cap\Z$ for one such list. The remaining problem is
to choose $0\le p_i\le v_i$ with $p_i+p_j\le128$ and
$r_i+r_j\le128$ for $i\ne j$, where $r_i=v_i-p_i$. Let $m$ count
the $v_i>64$ and let $b$ be the second largest magnitude, padded by zero.

\begin{proposition}[Minimum mass]\label{prop:mass}
Set $c=\max(64,128-b)$. The choice $p_i=\min(v_i,c)$ minimizes
$\sum_i r_i$. In fact its mass lower bound needs only primary cleanliness.
\end{proposition}
\begin{proof}
If $b\le64$, all but a largest magnitude are at most $b$ and the sum
of the largest two clipped entries is at most $c+b=128$. Otherwise
$c=64$. All residuals are at most $64$. For optimality, any competing
value above $c$ must be the only such value. If it exceeds $c$ by
$\delta>0$, some other entry originally at least $b$ retains at most
$128-c-\delta$. Its clipped value is at least $128-c$, so this loss
pays for the entire excess. All remaining entries are bounded by their
clipped values. The sum retained is maximal.
\end{proof}

This argument is formalized in \asrc{Optimal}{max_kept} and
\asrc{Split}{optimal}, the latter comparing even against aligned integer
primary lists satisfying the pair bound. The result alone does not
determine the smallest support. For that question an unchanged large
entry plays the role of a pivot.

\begin{theorem}[Support and the price of sparsity]\label{thm:both}
When $m=0$ the zero correction suffices. Otherwise take a smallest
magnitude $h>64$ and set aside its \emph{one} occurrence. On the remaining
positions put $s_i=(v_i+h-128)_+$. The minimum support is $m-1$ exactly
when
\begin{equation}\label{eq:both}
 s_i=0\ \text{for each }v_i\le64,\qquad
 s_i+s_j\le128\ \text{for each }i\ne j.
\end{equation}
It is $m$ otherwise. When~\eqref{eq:both} holds and $m\ge2$, the least
mass among support minimizers exceeds the global minimum mass by
\begin{equation}\label{eq:price}
  (m-2)(h-64).
\end{equation}
In the other cases both optima can be attained together.
\end{theorem}
\begin{proof}
Clipping to $64$ gives support $m$. At most one large value can be
unchanged. To save an entry, keep a large value $u$ in full, change all
other large entries and leave every small entry alone. Every remaining
primary must be at most $128-u$. This forces each residual to be at least
$(v_i+u-128)_+$. Taking exactly these residuals works if and only if
the two tests in~\eqref{eq:both} hold for $u$, since the other primary
entries are now below $64$. If $u\ne h$, exchange pivots. The new
residual on $u$ equals the old one on $h$, and every other residual
weakly decreases. Thus it suffices to test $h$, which also minimizes
mass among successful pivots.

With $m\ge2$, Proposition~\ref{prop:mass} has $c=64$. Keeping $h$
saves $h-64$ units of correction there and adds $h-64$ on each of the
other $m-1$ large entries. This proves~\eqref{eq:price}. When $m=1$
the mass rule clips only if the sole large entry conflicts with a small
one, exactly the case where a correction is necessary.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.038cm,y=.64cm,font=\small]
\foreach \x/\name/\keep/\drop/\bkeep/\bdrop/\full in
 {0/1/64/16/55/25/80,109/2/64/11/55/20/75,218/3/64/9/73/0/73}
 {
 \begin{scope}[shift={(\x,0)}]
 \node at (40,1.03) {Row \name\quad $v=\full$};
 \fill[ink!85] (0,-.36) rectangle (\keep,.36);
 \fill[rust!85] (\keep,-.36) rectangle (\full,.36);
 \node[white] at (.5*\keep,0) {\keep};
 \node[anchor=west,rust,inner sep=2pt] at (\full,0) {+\drop};
 \fill[ink!85] (0,-1.56) rectangle (\bkeep,-.84);
 \fill[rust!85] (\bkeep,-1.56) rectangle (\full,-.84);
 \node[white] at (.5*\bkeep,-1.2) {\bkeep};
 \ifnum\bdrop>0 \node[anchor=west,rust,inner sep=2pt] at (\full,-1.2) {+\bdrop};\fi
 \end{scope}
 }
\node[anchor=east] at (-4,0) {Min.\ mass};
\node[anchor=east] at (-4,-1.2) {Min.\ support};
\end{tikzpicture}
\caption{The column $(80,75,73)$ under contract III. Dark segments are
retained weights, lighter end segments are residuals. Leaving $73$
unchanged forces a cap of $55$ on the other entries. The correction shrinks
from three entries to two, while its mass rises from $36$ to $45$.}
\label{fig:mass}
\end{figure}

Figure~\ref{fig:mass} illustrates the positive price when $m=3$.
The two tests take linear time per column using maxima with multiplicity.
The choice of signs and columns separates for these objectives because
every row pair must be admissible. The union of nonzero rows has a different
optimization domain. For a \emph{fixed} correction the smallest gathering
mask is exactly that union (\asrc{Mask}{mask_minimal}). A smaller mask
misses a nonzero coefficient and cannot reproduce its dot product on
all inputs. The mask is an ordered selection when used to index stored
rows. The activation gather and the packed coefficients must agree on
that order. \asrc{Plan}{verify_sound} links a checked canonical plan to
the computed mass and the per-source obligations. It does not optimize
the union jointly over alternative splits.

\subsection{Replacing the cap while keeping its lower bound}
The column in Section~\ref{sec:client} has $m=2$, so a successful
pivot costs no additional mass. Keep the first $127$. Its three
partners in possible packings must then have primary values at most
one. Listing~\ref{lst:pivot} calls \code{Free.kept} from the
paper's supplement and applies \code{optimal} from the published
\code{DeploymentAudit.Split} module. The import \code{PairClient}
supplies the column decoded in Section~\ref{sec:client}.
\begin{lstlisting}[float=htbp,caption={A minimum-mass split with a single residual (\texttt{PivotClient.lean})},label={lst:pivot}]
import PairClient
import Free
open DeploymentAudit

def alt := Free.kept 127 [1,127,1]
def primary := alt.map fun a => (a.p : Int)
def residual := alt.map fun a => (a.r : Int)

theorem checkedSplit :
    List.zipWith ($\cdot$ + $\cdot$) primary residual = col $\land$
    Bytes primary $\land$ Bytes residual $\land$
    Clean primary $\land$ Clean residual $\land$
    residual = [0,0,126,0] $\land$ Free.supp alt = 1 := by
  decide +kernel

theorem leastMass (ys : List Int) (safe : Clean ys)
    (size : col.length = ys.length) :
    distance col primary $\le$ distance col ys := by
  have eq : distance col primary = mass col := by decide +kernel
  rw [eq]
  exact optimal (by decide +kernel) safe size
\end{lstlisting}
Here \code{primary} is $[127,1,1,1]$. The two \code{Clean} hypotheses
required for separate scheduling are proved by evaluation, together
with the byte bounds. The old repair and this one both move 126 units.
The theorem \code{leastMass} quantifies over arbitrary aligned clean
primary columns. The support falls from two to one. Zero support would
leave the offending pair untouched.

This example locates the change needed in a deployment checker.
For a new split, the client must first reconnect its rows to their
positions in the original column. \code{Free.kept} takes the pivot
first. In the displayed instance that occurrence was already first.
For an arbitrary pivot the caller must undo the permutation before
forming a shared mask. The existing \asrc{Mask}{mask_minimal} can
then be applied to those residuals. It certifies the smallest mask
\emph{for that split}. Section~\ref{sec:gather} studies the remaining
freedom to change the split.

\subsection{Intermediate support budgets}
The price formula yields the whole tradeoff across a matrix. Index
the groups by sign and column and start from the canonical clipping
rule in Proposition~\ref{prop:mass}. Write $N_0$ and $M_0$ for its
total support and mass. In each group with $m\ge2$ satisfying
\eqref{eq:both}, record one price~\eqref{eq:price}. Sort the resulting
list as $p_1\le\cdots\le p_L$, retaining zeros and repetitions.

\begin{corollary}\label{cor:frontier}
Under contract III the least mass with at most $N_0-q$ nonzeros is
\begin{equation}\label{eq:frontier}
                    M_0+\sum_{i=1}^q p_i,\qquad 0\le q\le L .
\end{equation}
A larger saving is impossible.
\end{corollary}
\begin{proof}
In a group with at most one large entry, canonical clipping already
minimizes both costs. Each other group can reduce support by at most
one. A saving of $q$ therefore requires at least $q$ distinct eligible
groups, even if support increases elsewhere. Each of those groups pays
at least its price. No group can reduce its mass below the initial one.
Conversely, use the pivot construction for the $q$ cheapest groups and
leave the others unchanged. Arbitrary-order safety allows independent
choices for the two signs and across columns.
\end{proof}

Thus a zero price can make the canonical minimum-mass point dominated.
A support budget counts coefficients. A budget on the number of distinct
rows read across columns would not separate this way.

\section{Minimizing the number of gathered rows}\label{sec:gather}

Suppose a single gather must supply the correction for all columns
sharing an activation. A row can be omitted only when every correction
in it vanishes. In contract III, how many rows can we omit by changing
the decomposition itself? An answer based solely on conflicting pairs
misses a second obstruction. For example, consider three entries
of magnitude 100 with the same sign. Leaving any one unchanged forces
the other primaries down to at most 28. The two corrections of at least
72 would then conflict. All three rows must be gathered even though
any two rows meet every conflicting pair.

Use the magnitude columns $v$ of Section~\ref{sec:free}, one for
each sign and each original column. A row $i$ is \emph{forced} if
there exist a magnitude column and two other distinct rows $a,b$
such that
\begin{equation}\label{eq:triple}
                 2v_i+v_a+v_b>384 .
\end{equation}
On the remaining rows form a graph with an edge $ij$ whenever some
magnitude column has $v_i+v_j>128$.

\begin{theorem}[Gather criterion]\label{thm:gather}
A set $U$ of rows can be omitted simultaneously under contract III
if and only if it contains no forced row and is independent in the
remaining graph. Thus the minimum size of a common gather is the number
of forced rows plus the minimum vertex cover size of this graph.
\end{theorem}
\begin{proof}
Projection onto the intervals between zero and the original weights
preserves every zero correction. Work with one magnitude column.
If $i\in U$ then $p_i=v_i$. For distinct $a,b$ different from $i$,
sum the inequalities $p_a+v_i\le128$, $p_b+v_i\le128$ and
$(v_a-p_a)+(v_b-p_b)\le128$. This precludes~\eqref{eq:triple}.
Two omitted rows must also pass the pair test in the primary.

Conversely, if every $v_i$ on $U$ is at most 64, clip the primary at
64. Otherwise there is exactly one $i\in U$ with $v_i>64$.
Keep it and cap the other primaries at $128-v_i$. Independence keeps
the other entries on $U$ unchanged. The primary is clean. A residual
pair containing a zero is safe, and if two residuals are positive their
sum is $v_a+v_b+2v_i-256\le128$ by non-forcing. The construction works
independently in every column with the \emph{same} omission set $U$.
Taking complements gives the size formula.
\end{proof}

\begin{corollary}
With unbounded matrix dimensions, deciding whether a gather of size
at most $q$ suffices is NP-complete.
\end{corollary}
\begin{proof}
The criterion is a polynomial verification procedure. Given a graph,
use one row per vertex and one column per edge, containing 65 at its
endpoints and zero elsewhere. There are no forced rows and the graph
in Theorem~\ref{thm:gather} is the input graph. This reduces vertex
cover~\cite{karp} to the decision problem.
\end{proof}

This complexity statement concerns the pair constraints with exact
widened arithmetic, independently of the sufficient fixed-word size
bound in Section~2. It is the shared mask across a variable number of
columns that permits arbitrary graphs.

\subsection{How the certificate works}
The producer records a triple for each forced row and a witnessing
column for each remaining edge. It proposes an omission set and gives
an upper bound on the size of every independent set. At a node with
vertex set $V$ it may delete the closed neighbourhood $N[i]$ of a
vertex if that neighbourhood is a clique, charging one for the deleted
vertices. Otherwise the node can branch on whether $i$ is retained.
For the independence number $\alpha$ the two bounds are
\begin{align*}
 \alpha(V)&\le1+\alpha(V\setminus N[i]) &&\text{in the clique case},\\
 \alpha(V)&\le\max\{\alpha(V\setminus\{i\}),1+
                   \alpha(V\setminus N[i])\} &&\text{in general}.
\end{align*}
Leaves must be empty. In the clique case adjoining $i$ to an independent
set of the remaining graph attains the bound.
The producer uses the first available clique deletion and otherwise
branches on a largest-degree vertex. These are standard independent-set
techniques~\cite{strash}. The certificate checks only the inequalities.

\section{Formalization and checking}
The library proofs go from arithmetic on $\Z$ to word bounds and the
interpretation of a certificate. The clients in Sections~\ref{sec:client}
and~\ref{sec:free} import the published modules directly. The remaining
supplementary proofs factor out two finite
optimization problems on $\N$. In \code{anc/Residual.lean}, a piece
records $(d,a,b)$. The predicate \code{fits} expresses
$0<d\le a+b\le128$ and the pairwise inequalities in~\eqref{eq:fits}.
The following is the main type, with notation as in the source.
\begin{lstlisting}
theorem optimum (ds : List Nat) (v : $\forall$ d $\in$ ds, 0 < d $\land$ d $\le$ 128) :
    $\exists$ xs, exactPlan ds xs $\land$
      (save ds $\rightarrow$ cost xs + 1 = base ds) $\land$
      ($\neg$save ds $\rightarrow$ cost xs = base ds) $\land$
      $\forall$ ys, ds.Perm (ys.map Piece.d) $\rightarrow$ fits ys $\rightarrow$ cost xs $\le$ cost ys
\end{lstlisting}
Only the witness in \code{exactPlan} must hit each demand exactly.
The lower bound allows oversupply and uses \code{List.Perm} to move
one pivot to the front, retaining duplicate occurrences. If a competitor
saves on that pivot, every remaining cost is bounded below pointwise.
A list-sum equality then forces pointwise equality on the tail.

In \code{anc/Free.lean}, the corresponding \code{Free.optimum} ranges
over pairs $(v,p)$ satisfying both sets of pair inequalities and $p\le v$.
The theorem \code{Free.first_pivot} reduces existence of a successful
pivot to the test after erasing one occurrence of the smallest large
value. For $m\ge2$, \code{Free.mass_lower} proves that any primary entry
$p>64$ forces mass at least
$\sum_i(v_i-64)_+ + (m-2)(p-64)$. In a support-saving plan at least
one such entry is unchanged. The theorem \code{Free.price} constructs a
minimum-support plan under the pivot hypothesis, proves its exact mass
and compares it with all plans on permutations of the magnitudes.

In \code{anc/Gather.lean} the theorem \code{Gather.graph_iff}
characterizes feasible omission sets for magnitude columns.
It proves the two directions of Theorem~\ref{thm:gather}.
The executable
unpacks a row-major byte matrix into the two signs. It checks every
proposed triple and edge used for the upper bound on omissions. Missing
edges can only weaken that bound. To establish attainability the checker
reconstructs both passes, checks both pair conditions and verifies all
claimed omissions. The resulting theorem in the namespace
\code{Gather} has the following type.
\begin{lstlisting}
theorem optimal {h : Hints} {t : Proof} (ok : accept w n m h t xs) :
    valid w n m xs $\land$ $\forall$ ys, valid w n m ys $\rightarrow$ ys.length $\le$ xs.length
\end{lstlisting}
Here \code{n} is the row count, \code{m} the number of magnitude
columns and \code{xs} the list of omitted rows without duplicates.

The sign reduction and Corollary~\ref{cor:frontier} are proved on paper.
The numerical code implements these steps. The Lean proofs are independent
of Python and of the matching solver. Their axiom reports list \code{propext}, \code{Classical.choice}
and \code{Quot.sound}.

\section{Experiments on fixed weights}\label{sec:exp}
We replayed the signed-byte certificates for the six-layer MiniLM encoder
in~\cite{model}. The parser checks a pinned SHA-256 digest and takes the
36 \code{MatMulInteger} nodes with constant two-dimensional signed-byte
weight arrays and zero weight zero points. The shared policy groups
nodes with the same activation, activation zero point and reduction
dimension. Six groups consist of the three attention projections and
18 groups are single matrices. The independent policy assigns an order
to every projection. The file name identifies a VNNI export. Here the
weights are input data for the pair-saturation model. We make no
inference about the instruction dispatched by an inference runtime.

\begin{table}[tb]
\centering\small
\caption{Correction entries on MiniLM, summed over six layers. The first
two cost columns use the same pairs in both passes. The final column
allows arbitrary correction order for the selected shared primary.}
\label{tab:model}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Family & $K\times N$ & Adjacent & Shared min.\ I & Free correction II\\
\midrule
Query, key, value & $384\times1152$ &28,635&13,371&13,430\\
Attention output & $384\times384$ &9,527&1,875&1,882\\
Expansion & $384\times1536$ &39,647&20,026&20,095\\
Contraction & $1536\times384$ &7,429&215&215\\
\midrule
Total & &85,238&35,487&35,622\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Pairing and order reuse}
For the shared policy the checker covers $8\,396\,928$ unordered edges
across 24 groups, with seven priced cuts. The independent policy covers
$9\,279\,360$ edges across 36 groups, with five cuts. Edge counts
include inequalities trivial by sign. Each group supplies a permutation
and an equal dual value. A separate NumPy computation recounts both
the adjacent and chosen defects against the actual weights.

Table~\ref{tab:model} shows a reduction of $49\,751$ entries, or
$58.37\%$, relative to adjacent pairing. Independent orders further
reduce the query, key and value cost to $5\,852$ and the total to
$27\,968$. Sharing thus costs $7\,519$ entries for twelve fewer orders.
Under contract II the independent plans cost $28\,059$ and the shared
plans cost $35\,622$. The increases of $91$ and $135$ reflect collisions
among the larger residuals. On the original adjacent order, contract II
costs $85\,822$.

\begin{table}[tb]
\centering\small
\caption{Three objectives under arbitrary packing of both passes.
Gather sizes are summed over the 24 groups. Bold entries are minima.
The last row imposes no secondary objective.}
\label{tab:arbitrary}
\begin{tabular}{@{}lrrr@{}}
\toprule
Rule & Nonzeros & Mass & Gathered rows\\
\midrule
Minimum mass, canonical clip &784,576&\textbf{14,339,777}&15,964\\
Minimum support, then mass &\textbf{773,539}&14,539,721&15,957\\
Minimum gathered rows &789,879&14,433,402&\textbf{15,697}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{No order guarantee}
The count grows sharply for contract III (Table~\ref{tab:arbitrary}).
For example, two very large weights can occupy different primary pairs
under I but conflict under III regardless of the other rows. The
support-optimal rule saves $11\,037$ entries over the canonical minimum-mass
rule. Summing~\eqref{eq:price} over both signs of all columns predicts
an additional mass of $199\,944$, which equals the difference of the
computed norms. Neither objective is a latency model. In particular the
change in gathered rows is small and backend-specific packing or gather
costs may dominate.

Figure~\ref{fig:prices} gives the intermediate optima. Of the 11,037
eligible groups, 125 have zero price. One can therefore reduce support
to $784\,451$ with no increase in mass. The first 5,000 savings together
cost $47\,618$. The last 1,037 alone cost $42\,723$. The largest
individual price is 93, attained twice.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.91cm,y=1.6cm,font=\footnotesize]
  \foreach \v/\lab in {0/0,.5/50,1/100,1.5/150,2/200} {
    \draw[slate!22] (0,\v)--(11.25,\v);
    \node[anchor=east] at (-.08,\v) {\lab};}
  \draw[ink] (0,2.06)--(0,0)--(11.3,0);
  \foreach \v in {0,2,4,6,8,10} {
    \draw[ink] (\v,0)--(\v,-.05);
    \node[anchor=north] at (\v,-.06) {\v};}
  \node[rotate=90] at (-1.13,1) {Extra mass (thousands)};
  \node at (5.65,-.51) {Entries saved (thousands)};
  \draw[very thick,ocean,line join=round] plot coordinates {
(0,0) (0.125,0) (0.203,0.00078) (0.337,0.00346) (0.473,0.00754)
 (0.688,0.01614) (0.903,0.02689) (1.209,0.04525) (1.485,0.06457) (1.892,0.09713)
 (2.252,0.12953) (2.695,0.17383) (3.095,0.21783) (3.58,0.27603) (4.009,0.3318)
 (4.493,0.39956) (4.943,0.46706) (5.464,0.55042) (5.9,0.62454) (6.363,0.70788)
 (6.748,0.78103) (7.186,0.86863) (7.563,0.9478) (7.951,1.03316) (8.217,1.09434)
 (8.608,1.18818) (8.836,1.24518) (9.121,1.31928) (9.319,1.37274) (9.555,1.43882)
 (9.684,1.47623) (9.89,1.53803) (9.992,1.56965) (10.107,1.60645) (10.191,1.63417)
 (10.297,1.67021) (10.345,1.68701) (10.458,1.72769) (10.499,1.74286) (10.563,1.76718)
 (10.591,1.7781) (10.659,1.8053) (10.672,1.81063) (10.73,1.83499) (10.736,1.83757)
 (10.778,1.85605) (10.79,1.86145) (10.827,1.87847) (10.829,1.87941) (10.869,1.89861)
 (10.891,1.90961) (10.9,1.9142) (10.917,1.92304) (10.936,1.9333) (10.938,1.9344)
 (10.948,1.94) (10.952,1.94228) (10.961,1.9475) (10.962,1.94809) (10.976,1.95649)
 (10.984,1.96145) (10.986,1.96271) (10.99,1.96527) (10.991,1.96592) (11.002,1.97318)
 (11.011,1.9793) (11.012,1.97999) (11.014,1.98139) (11.015,1.9821) (11.022,1.98714)
 (11.023,1.98788) (11.025,1.98938) (11.027,1.9909) (11.028,1.9917) (11.031,1.99413)
 (11.032,1.99495) (11.033,1.99579) (11.034,1.99666) (11.035,1.99758) (11.037,1.99944)
};
  \fill[rust] (5,.47618) circle (2pt);
  \draw[slate] (5,.51)--(4.5,.94);
  \node[above] at (4.5,.94) {$(5\,000,47\,618)$};
  \fill[rust] (11.037,1.99944) circle (2pt);
  \node[anchor=east] at (10.91,2.04) {$(11\,037,199\,944)$};
\end{tikzpicture}
\caption{Exact minimum increase in correction mass for a required
saving relative to canonical clipping. Segments join consecutive
price classes in the measured histogram. Labels use unscaled counts.
Only integer savings are feasible.}\label{fig:prices}
\end{figure}

\subsection{What can be saved by optimizing the gather?}
The graph reduction identifies 15,227 forced rows out of 16,128 before
any branching. The reduced graphs have 3,850 edges in total, all in
the contraction layers. The certificates use 894 clique deletions and
32 branch nodes across the 24 groups. In Table~\ref{tab:gathers}, for
example, 1,318 rows are forced in the second layer. Of the remaining
218 rows an independent set can contain at most 101. The supplied set
has exactly that size.

\begin{table}[tb]
\centering\small
\caption{One common gather per contraction projection, out of 1,536 rows.
Edges are counted after deleting forced rows. The last column is the
minimum over all legal decompositions under contract III.}
\label{tab:gathers}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Layer & Forced & Edges & Branches & Canonical & Minimum\\
\midrule
1 &1,494&55&1&1,528&1,509\\
2 &1,318&916&30&1,498&1,435\\
3 &1,231&1,459&0&1,480&1,400\\
4 &1,482&120&0&1,531&1,505\\
5 &1,494&29&0&1,528&1,506\\
6 &1,299&1,271&1&1,488&1,433\\
\midrule
Total &8,318&3,850&32&9,053&8,788\\
\bottomrule
\end{tabular}
\end{table}

The other groups require 2,304 rows across the shared attention inputs,
2,303 across attention outputs and 2,302 across expansions. The compiled
checker accepted the 24 exact optima and refused a tree ending too early
and a proof missing its forced-row witnesses. The resulting gather
uses 267 fewer rows than the canonical solution. Our particular
witness uses 5,303 \emph{more} nonzero entries and 93,625 more units
of mass. Different minimum gathers can admit different secondary costs.

\subsection{Controls and reproducibility}
For II we enumerated all two-piece distributions of both demands on each
of the $8\,256$ unordered pairs from $1$ through $128$ with repetition.
We also checked singleton and balanced patterns on $2\,024$ triples from
22 threshold values. For III we used a separate 22-value grid including
zero. For each of its $2\,024$ triples we enumerated the first two retained
values and chose the greatest feasible third value. This is exhaustive
for the lexicographic objective since increasing the third primary only
improves its residual and its support. All comparisons agreed. The two
grids and full aggregate records are in \code{anc/pairing.py} and
\code{anc/pairing.json}.

The source revisions are
\href{\githome/lean-quantization/tree/a879c06724a2625516683b784b7ccac313d7aac3}{\texttt{lean-quantization} at \texttt{a879c0672}}
and
\href{\githome/lean-quant-audit/tree/f0189bc9d044d8d8f13e84469170fe7aa7c205be}{\texttt{lean-quant-audit} at \texttt{f0189bc9d}}.
With both checkouts in a directory \code{ROOT}, run
\code{python3 -S anc/clients.py ROOT} from the extracted paper. This
checks the three printed clients with both libraries on the import
path. No ONNX installation or matching solver is needed for this step.
The auxiliary files \code{Residual}, \code{Joint}, \code{Free} and
\code{Gather} contain the new optimization results. They can be checked
without either application package.
With Lean 4.35.0, Python 3.13 and the model in~\cite{model}, run from
the former checkout. Here \code{A} is the absolute path to the ancillary
directory and \code{MODEL} the path to the ONNX file.
\begin{lstlisting}
T=$\$$(mktemp -d)
lean --trust=0 --root="$\$$A" -o "$\$$T/Residual.olean" "$\$$A/Residual.lean"
LEAN_PATH="$\$$T" lean --trust=0 "$\$$A/Joint.lean"
python -S "$\$$A/cycles.py" > cycles.json
diff "$\$$A/cycles.json" cycles.json
lean --trust=0 "$\$$A/Free.lean"
lean --trust=0 "$\$$A/Gather.lean"
lake build qassign
python -m pip install -r requirements-model.txt
python "$\$$A/pairing.py" . "$\$$MODEL" > replay.json
diff "$\$$A/pairing.json" replay.json
python "$\$$A/gather.py" . "$\$$MODEL" > gather.json
diff "$\$$A/gather.json" gather.json
\end{lstlisting}
The pairing script reuses the supplied certificates. The gather
script generates new proofs and compiles a temporary Lake checker. The model-scale calculation
depends on the ONNX reader, byte extraction, group construction, certificate
parser, compiled Lean checker and numerical recount. The matching theorem
is a kernel-checked implication from acceptance. The large acceptance
runs are executions of compiled code. The six-row instance in
Figure~\ref{fig:cut} can be checked directly in the kernel.

\section{Related work}
\paragraph{Saturation and accumulation.}
The instruction manual~\cite{intel} and the oneDNN documentation~\cite{dnn}
identify the narrow intermediate. ONNX Runtime discusses range reduction
and unsigned weights as mitigations~\cite{ort}. A2Q~\cite{a2q} constrains
weights during training to guarantee accumulator safety. AXE~\cite{axe}
extends accumulator-aware techniques to post-training quantization and
multistage accumulation. PQS~\cite{pqs} combines structured pruning
and quantization with a sorted accumulation schedule. Markov Greedy
Sums~\cite{mgs} exploits ordering
and a wider fallback to use narrow accumulation efficiently. Our inputs
are already quantized and the task is exact preservation of their integer
map. The safety test is specialized to one horizontal addition before
widening. In particular, a widened four-product dot instruction has a
different arithmetic contract.

\paragraph{Channel transformations.}
Outlier channel splitting~\cite{ocs} duplicates channels to reduce
outlier magnitudes before quantization. RPTQ~\cite{rptq} groups channels
of similar activation range through reordering. Both motivate changes of
representation that leave the intended computation intact. The costs
in~\eqref{eq:edge} and~\eqref{eq:save} arise from inter-row constraints
on stored bytes. They depend neither on a calibration distribution nor
on a tolerance for reconstruction error.

\paragraph{Matching certificates.}
The dual bound belongs to classical matching theory~\cite{edmonds}.
Blossom V~\cite{blossom} gives a general-purpose minimum-cost algorithm.
CSLib Frontier~\cite{cslib} already formalizes scaled integer duals, odd
cuts, weak duality and complementary slackness for weighted matching in
Lean. Our use of the bound lies in deriving costs from signed byte arrays,
connecting a certified matching to sparse primary repair and enforcing a
shared order across projections.

\"Oncan, Zhang and Punnen~\cite{conflict} study perfect matchings
with explicit conflicts between edges. They prove hardness even on
disjoint four-cycles. We use the same binary choice of matching.
In Theorem~\ref{thm:joint} every row pairing is allowed. The constraints
and the unit penalty for coincident choices must both be realized
by the bytes of the matrix. The sharp threshold comes from the
smallest weight at which two single corrections can conflict.

The general idea of certifying a
graph search is also established. Gocht et al.~\cite{gocht} certify
clique and common subgraph computations using proof logging. Our
small tree checker links its bound to the particular signed weights
by verifying each obstruction used in the reduction.

\section{Conclusion}
An exact repair depends on two pieces of information that a deployment
interface can expose explicitly. Which pairings must each pass tolerate,
and which cost should the repair minimize? With a fixed primary order
the price of making the residual safe is explicit. Choosing the primary
order too introduces a sharp change in complexity at magnitude 97.
With no order guarantees the support and mass tradeoff separates by
column and sign. The edge and column tests agree once they both
range over every pair. Their clients can therefore share a test while
choosing different costs. Minimizing the gather couples the columns again and
can require a correction with more nonzeros.

\section*{Acknowledgment}
A generative AI tool (AI) drafted the manuscript and assisted with
the literature review, supplementary Lean proofs, experiments and
typesetting.

\end{document}